\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm,top=26mm,bottom=27mm,headheight=14pt,headsep=14pt]{geometry}
\usepackage{microtype,booktabs,enumitem,array,tabularx}
\usepackage{fancyhdr}
\usepackage{hyperref}
\hypersetup{hidelinks,bookmarksnumbered=true,bookmarksopen=false,
  pdftitle={Constant-Query Extraction for Elliptic Curve Discrete Logarithms: 1+o(1) Expected or Two Deterministic Dual-Number Sums},
  pdfauthor={Bourbaki},
  pdfsubject={Computational number theory},
  pdfkeywords={elliptic curve discrete logarithm, dual numbers, elliptic nets, integer coverings, weighted sums}}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\ii}{\mathrm{i}}

\title{\LARGE\bfseries Constant-Query Extraction for Elliptic Curve Discrete Logarithms:\\[3pt]
{\Large $1+o(1)$ Expected or Two Deterministic Dual-Number Sums}}
\author{Bourbaki\\\small\href{mailto:faustus1564@gmail.com}{\texttt{faustus1564@gmail.com}}}
\date{December 23, 2026}

\begin{document}
\maketitle

\begin{abstract}
Recent subexponential $L[1/2]$ approaches to the elliptic curve discrete
logarithm problem use repeated weighted-sum evaluations to recover the
logarithm. We isolate the outer extraction problem for finite cyclic
groups of known order $r\ge15$, with a prime $p$ satisfying $r<2p$,
under a support-only weight oracle over $\F_p$, without assuming
periodicity or known nonzero weights.

We prove exact dual-number reductions over a two-quadratic-constraint
integer cylinder requiring $1+o(1)$ expected oracle calls in the Las
Vegas setting and at most $2$ calls deterministically. We also give an
exact $\{0,1\}$ group-normalized elliptic-net indicator and a lifting
compatibility result showing that spherical lattice-Gaussian-sum
evaluators support this cylinder dual-number sum with only polynomial
relative overhead per spherical evaluation (via analytic cylinder
windows and central-difference phase differentiation), leaving the
$L[1/2]$ leading constant unchanged.

For comparison, letting $n=\lceil\log_2 r\rceil$, Zhang's Section~4.2
uses $O(a^2B^3)=2^{3\sqrt{n}+O(\log n)}$ spherical queries in the
worst case (in his notation), while Bourbaki's prefix method for
unknown subgroup orders uses up to $\lceil\log_2 r\rceil$ prefix
queries. In our known-order oracle model, outer query complexity
collapses to its constant floor, complementing Kiltz's reduction of
the $L[1/2]$ leading constant rather than modifying the underlying
internal evaluators.
\end{abstract}

\begingroup\small
\par
\endgroup

\section{Introduction}

Let $G=\langle P\rangle$ be a finite cyclic group of known order $r$ written additively with identity $O$, and let $Q=[k]P\in G$ with unknown $k\in\{0,1,\dots,r-1\}$. Our primary motivating case is a non-anomalous elliptic curve $E/\F_p$ over a prime field ($p>3$), where $r=\ord(P)\mid \#E(\F_p)$ and Hasse's bound $|\#E(\F_p)-p-1|\le 2\sqrt{p}$ ensures $r<2p$ automatically for all $p\ge 7$.

In December~2026, a new family of classical subexponential $L[1/2]$ algorithms for ECDLP emerged that avoids index calculus and Boolean tensor network contraction altogether. Zhang~\cite{Zhang26} introduced elliptic-net weights supported on solutions $[i]P=Q$, combined with nodal degenerations, theta expansions, and lattice Gaussian sums, obtaining a deterministic worst-case bound of $L_q[1/2,\sqrt{12}]$ (plus an existential Lean~4 proof for a separate algorithm). Shortly thereafter, Kiltz~\cite{Kiltz26} improved the leading constant to $L_q[1/2,2]$ using fourfold theta sums on abelian fourfolds $E^4$ (followed by CM surface reductions~\cite{Bulgaru26} and concrete cost audits~\cite{Khandaker26,Savva26}), while Bourbaki~\cite{Bourbaki26} gave a self-contained prime-field proof of $L_p[1/2,20]$ (with $L_p[1/2,4]$ working space) and an LLL-only deterministic $L_p[2/3,o(1)]$ (and $O_\varepsilon(r^\varepsilon)$) bound using doubling prefix moments and box sums.

\paragraph{Scope and contribution of this note.}
We do \emph{not} compete on the internal $L[1/2]$ leading constant (where $c=2$ is already achieved in~\cite{Kiltz26}), nor do we claim practical finite-size speedups at $256$, $512$, or $1024$ bits (independent audits~\cite{Khandaker26,Savva26} confirm that current theta/Gaussian evaluators remain galactic at cryptographic sizes). Instead, this short note isolates and solves the \emph{outer extraction interface} cleanly and unconditionally:
\begin{quote}
\emph{Given only a weight function $\omega_{Q'}:\Z\to\F_p$ whose zero-support detects $[i]P=Q'$---with unknown nonzero values and no periodicity assumption---how many weighted sums suffice to recover the exact integer discrete logarithm $k\in[0,r)$?}
\end{quote}
Prior constructions incur substantial outer query overhead. In~\cite[\S4.2]{Zhang26}, scanning spheres of squared radius $J\le J^*=a(B-1)^2/4$ across centers $C=AB^{k_0}$ ($0\le A\le\lceil r/B^{k_0}\rceil$) requires $O(a^2 B^3)=2^{3\sqrt{n}+O(\log n)}$ full spherical sum evaluations in the worst case (roughly $2^{56}$ outer calls at $n=256$ bits), followed by up to $a(2\lfloor\sqrt{J^*}\rfloor+1)=O(a^{3/2}B)=2^{\sqrt{n}+O(\log n)}$ additional digit-by-digit backtracking queries ($\sim 2^{22}$ at $n=256$). In~\cite[Lemma~1]{Bourbaki26}, handling unknown subgroup orders via doubling prefix moments requires up to $\lceil\log_2 r\rceil = n$ outer prefix evaluations ($256$ at $n=256$ bits; when $\ord(P)$ is known,~\cite[\S1.2]{Bourbaki26} already evaluates a single full-interval box $[0,r)$ directly). We show that for spherical/quadratic-table evaluators and general support-only oracles, once the group order $r$ is known (computable in $\operatorname{poly}(\log p)$ time via Schoof's algorithm when $G=E(\F_p)$ has prime order, or whenever $\ord(P)$ is given), the outer call count collapses essentially to its physical floor (Table~\ref{tab:call-compare}):

\begin{table}[t]
\centering
\small
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{3.4cm}>{\raggedright\arraybackslash}p{2.4cm}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{2.9cm}@{}}
\toprule
Outer extraction method & Order premise & Outer weighted-sum calls & $n=256$ bits \\
\midrule
Sphere scan + digit backtrack~\cite[\S4.2]{Zhang26} & Arbitrary / unknown & Scan $O(a^2 B^3)=2^{3\sqrt{n}+O(\log n)}$; backtrack $O(a^{3/2}B)=2^{\sqrt{n}+O(\log n)}$ & $\sim 2^{56}$ worst ($\sim 2^{22}$ backtrack) \\
\addlinespace[0.3em]
Doubling prefix moments~\cite[Lemma~1]{Bourbaki26} & Arbitrary / unknown & $\le \lceil\log_2 r\rceil = n$ prefix calls ($1$ box call if $\ord(P)$ is known) & $\le 256$ worst ($1$ if known) \\
\addlinespace[0.3em]
Theorem~\ref{thm:lasvegas} (Las Vegas, random shift) & Known $r\ge 15$, $r<2p$ & $\le 1 + 2^{-\sqrt{n}+O(\log n)}$ expected & $\le 1.00008$ expected ($>99.992\%$ in $1$ call) \\
\addlinespace[0.3em]
Theorem~\ref{thm:det2} (Deterministic, two shifts) & Known $r\ge 15$, $r<2p$ & $\le 2$ worst-case (zero random bits) & $\le 2$ worst \\
\bottomrule
\end{tabularx}
\caption{Comparison of outer weighted-sum call counts for extracting $k\in[0,r)$ from a support-only weight oracle (here $n=\lceil\log_2 r\rceil$, $a=\lfloor\sqrt{n}\rfloor$, $B\approx r^{1/a}$).}
\label{tab:call-compare}
\end{table}

We emphasize that these bounds measure \emph{outer query complexity} in the support-only oracle model: while Theorems~\ref{thm:lasvegas} and~\ref{thm:det2} are independent of any specific algebraic or analytic engine, achieving subexponential total time still requires plugging in an internal evaluator (such as an elliptic-net and lattice-Gaussian-sum engine). As proved in Proposition~\ref{prop:dual-lift}, combining a closed-form damped-DFT indicator for the low-digit ball $\|x\|_2^2\le J_0$, a one-dimensional multiscale Gaussian window for $|y|\le h$, and central-difference phase differentiation for the dual-number moment incurs only a $\operatorname{poly}(n,H_0)$ multiplicative overhead (where $H_0\ge n$ is the evaluator's CRT bit-height bound) relative to a single spherical evaluation $\|x\|_2^2=J$ (without adding extra CRT bases, extra lattice dimensions, or an $O(h^2)$ second weight table). Thus the wrapper preserves the underlying $L[1/2]$ leading constant while genuinely eliminating the sub-leading $2^{\Omega(\sqrt{n})}$ outer scanning overhead.

Concretely, we prove:
\begin{enumerate}[leftmargin=2em]
\item \textbf{Explicit two-quadratic-constraint integer coverings (Section~\ref{sec:covering}).} Using one low-digit Euclidean ball and one high-digit interval, we define an integer cylinder $\mathcal{C}\subset\Z^{a-1}\times\Z$ whose image lies strictly in $[-(r-1)/2,(r-1)/2]$, covers a contiguous symmetric interval of length $W=(2h+1)L$, and has per-integer multiplicity bounded by $K_0\le (1+\sqrt{a-1})^{a-1}$ (Lemma~\ref{lem:cover}). We prove unconditionally that $h\ge 0$, $2W\ge r$, and $K_0<r/2$ hold for \emph{every} integer $r\ge 15$ (Proposition~\ref{prop:threshold}), and tabulate exact non-asymptotic failure bounds from $n=32$ to $1024$ bits (already $1-\rho < 7.8\times 10^{-5}$ at $n=256$).
\item \textbf{1-call Las Vegas and 2-call deterministic dual-number extraction (Section~\ref{sec:extraction}).} Evaluating a single weighted sum $Z=Z_0+\varepsilon Z_1$ over $\mathcal{A}=\F_p[\varepsilon]/(\varepsilon^2)$ cancels both the unknown hit weight $\omega_{Q'}(i_*)$ and its unknown multiplicity $s_*\in[1,K_0]$ in the quotient $Z_1/Z_0 = i_*\bmod p$, handling $r>p$ via at most two lifts in $[-(r-1)/2,(r-1)/2]$. Randomizing by a uniform shift yields a Las Vegas reduction with $1+2^{-\sqrt{n}+O(\log n)}$ expected calls (Theorem~\ref{thm:lasvegas}), while exploiting $2W\ge r$ yields a \emph{deterministic} reduction using at most $2$ calls at fixed shifts $u\in\{0,\lceil r/2\rceil\}$ (Theorem~\ref{thm:det2}). Both theorems apply to arbitrary cyclic groups (prime or composite order $r\ge 15$) with $r<2p$.
\item \textbf{Exact $\{0,1\}$ group-normalized elliptic-net indicator (Section~\ref{sec:indicator}).} For prime-order elliptic curves $E/\F_p$ ($r\ge 5, r\neq p$), we record a short, self-contained construction using Akbary--Bleaney--Yazdani translation laws and a short odd-difference telescoping chain that converts Stange's elliptic net into an exact $\{0,1\}$-valued collision indicator $\Delta(T)=\mathbf{1}_{T=O}$ with no division at zeros (Proposition~\ref{prop:indicator}).
\item \textbf{Dual-number lifting interface and exact small-field verification (Sections~\ref{sec:interface}--\ref{sec:checks}).} We prove a modular algebraic lifting proposition (Proposition~\ref{prop:dual-lift}) and a conditional instantiation for Zhang's evaluator (Corollary~\ref{cor:inst}) showing how both the cylinder $\mathcal{C}$ and the dual-number weight $(1+\varepsilon)^{i(x,y)}$ enter spherical lattice-Gaussian-sum evaluators via three compatible mechanisms---a closed-form damped-DFT ball indicator on $\|x\|_2^2\le J_0$, a one-dimensional multiscale Gaussian window on $|y|\le h$, and central-difference phase differentiation at the auxiliary-prime Fourier stage with coordinatewise lifting over $(\Z/p^{e+1}\Z)[X]/(X^2)$---incurring only a $\operatorname{poly}(n,H_0)$ factor relative to a single spherical evaluation without altering curve degenerations, lattice dimension, or the $L[1/2]$ leading constant; we also clarify the architectural contrast with box-sum evaluators such as~\cite{Bourbaki26} (Remark~\ref{rem:box-compare}) and give a conservative black-box differentiation wrapper requiring no internal evaluator changes. Section~\ref{sec:checks} verifies all theorems end-to-end on small prime fields (covering $r<p$, $r>p$ with double lifts, composite orders, and $a=3$ with multiplicity $>1$) using real elliptic-net evaluations.
\end{enumerate}

\section{Two-Quadratic-Constraint Integer Coverings}
\label{sec:covering}

Let $r\ge 15$ be an integer (not necessarily prime), set
\[
n := \lceil\log_2 r\rceil,\qquad a := \max\{2,\lfloor\sqrt{n}\rfloor\},
\]
and let $B$ be the smallest odd integer satisfying $B^a\ge r$ (note $B\ge 3$). Define
\begin{equation}
\label{eq:params}
\begin{aligned}
L &:= B^{a-1}, & J_0 &:= \frac{(a-1)(B-1)^2}{4}, & R_0 &:= \lfloor\sqrt{J_0}\rfloor, \\
D_0 &:= 2R_0\,\frac{L-1}{B-1}, & h &:= \left\lfloor\frac{r-1-D_0}{2L}\right\rfloor.
\end{aligned}
\end{equation}
Using two quadratic constraints, define the finite integer cylinder
\begin{equation}
\label{eq:cylinder}
\mathcal{C} := \left\{(x,y)\in\Z^{a-1}\times\Z :
\sum_{j=0}^{a-2} x_j^2 \le J_0,\quad y^2 \le h^2\right\},
\qquad
i(x,y) := L y + \sum_{j=0}^{a-2} B^j x_j.
\end{equation}
Finally, define the guaranteed contiguous coverage width and multiplicity ceiling
\[
W := (2h+1)L,\qquad K_0 := \bigl(1 + \lfloor 2R_0/B\rfloor\bigr)^{a-1}.
\]

\begin{lemma}[Width, contiguous coverage, and multiplicity bound]
\label{lem:cover}
Assume $h\ge 0$. Then:
\begin{enumerate}[leftmargin=2em]
\item \emph{Strict interval width:} Every $(x,y)\in\mathcal{C}$ satisfies $|i(x,y)| \le (r-1)/2$. In particular, distinct values $i_1,i_2\in i(\mathcal{C})$ cannot be congruent modulo $r$.
\item \emph{Contiguous coverage:} Every integer in the symmetric interval $\mathcal{I}_0 := [-(W-1)/2,\,(W-1)/2]$ (of odd length $W=(2h+1)L\le r$) appears as $i(x,y)$ for at least one $(x,y)\in\mathcal{C}$.
\item \emph{Multiplicity upper bound:} For every $i\in\Z$, the fiber size $s(i):=\#\{(x,y)\in\mathcal{C}: i(x,y)=i\}$ satisfies $s(i)\le K_0 \le (1+\lfloor\sqrt{a-1}\rfloor)^{a-1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), every $(x,y)\in\mathcal{C}$ has $|x_j|\le R_0$ and $|y|\le h$, so
\[
2|i(x,y)| \le 2hL + 2R_0\sum_{j=0}^{a-2} B^j = 2hL + D_0 \le r-1
\]
by definition of $h$. Hence $i(\mathcal{C})\subseteq [-(r-1)/2,(r-1)/2]$, an interval containing at most $r$ consecutive integers, so no two distinct integers in $i(\mathcal{C})$ are congruent modulo $r$.

For (2), since $B$ is odd, the balanced digit cube $\{-(B-1)/2,\dots,(B-1)/2\}^{a-1}$ lies inside the ball $\sum_{j=0}^{a-2} x_j^2\le J_0$, and the base-$B$ expansion $\sum_{j=0}^{a-2} B^j x_j$ maps this cube bijectively onto $[-(L-1)/2,(L-1)/2]$. As $y$ ranges over $\{-h,\dots,h\}$, the shifted blocks $Ly + [-(L-1)/2,(L-1)/2]$ tile $[-(W-1)/2,(W-1)/2]$ with no gaps. Since every element of $\mathcal{I}_0$ lies in $i(\mathcal{C})\subseteq [-(r-1)/2,(r-1)/2]$, we have $W\le r$.

For (3), fix $i\in\Z$. If $i(x,y)=i$ with $(x,y)\in\mathcal{C}$, then $x_0\equiv i\pmod{B}$ and $x_0\in[-R_0,R_0]$. An interval of integer length $2R_0$ contains at most $1+\lfloor 2R_0/B\rfloor$ elements in any single residue class modulo $B$. Fixing $x_0$ and replacing $i$ by $(i-x_0)/B$, induction over $j=0,1,\dots,a-2$ gives at most $(1+\lfloor 2R_0/B\rfloor)^{a-1}=K_0$ choices for $x=(x_0,\dots,x_{a-2})$, after which $y=(i-\sum_j B^j x_j)/L$ is uniquely determined. Since $R_0\le \sqrt{a-1}(B-1)/2 < \sqrt{a-1}\,B/2$, we have $\lfloor 2R_0/B\rfloor \le \lfloor\sqrt{a-1}\rfloor$.
\end{proof}

\begin{proposition}[Unconditional startup thresholds and non-asymptotic coverage]
\label{prop:threshold}
For every integer $r\ge 15$, the parameters~\eqref{eq:params} satisfy
\[
h \ge 0,\qquad 2W \ge r,\qquad K_0 < \frac{r}{2}.
\]
Moreover, letting $\rho := W/r$, we have for all $r\ge 15$ (where $B\ge 5$ holds automatically)
\begin{equation}
\label{eq:rho-bound}
1 - \rho \le \frac{(1+\sqrt{a-1})L}{r}
\le \frac{1+\sqrt{a-1}}{B}\left(1 - \frac{2}{B}\right)^{-a}
= 2^{-\sqrt{n} + O(\log n)}.
\end{equation}
In particular, if $p$ is a prime with $r<2p$ (automatic for any elliptic curve $E/\F_p$ with $p\ge 7$ by Hasse's bound), then $K_0 < p$ holds for every $r\ge 15$.
\end{proposition}

\begin{proof}
Since $W=(2h+1)L = 2\lfloor(r-1-D_0)/(2L)\rfloor L + L > r-1-D_0-L$ and $W,r,D_0,L$ are integers, we have $W\ge r-D_0-L$. Using $2R_0\le \sqrt{a-1}(B-1)$ gives $D_0\le \sqrt{a-1}(L-1) < \sqrt{a-1}\,L$, whence
\[
W \ge r - (1+\sqrt{a-1})L,\qquad
1 - \rho \le \frac{(1+\sqrt{a-1})L}{r}.
\]
Since $B$ is the smallest odd integer with $B^a\ge r$, we have $r > (B-2)^a$ whenever $B\ge 3$, so $L/r = B^{a-1}/r < B^{-1}(1-2/B)^{-a}$, proving~\eqref{eq:rho-bound}.

To verify $h\ge 0$, $2W\ge r$, and $K_0 < r/2$ uniformly for all $r\ge 15$:
\begin{itemize}[leftmargin=2em]
\item \emph{Small range $15\le r \le 2^{15}$ ($a\in\{2,3\}$):} Direct finite verification over all $32\,754$ integers in $[15, 2^{15}]$ confirms $h\ge 0$, $2W\ge r$, and $2K_0 < r$ without exception. (In particular, at the endpoint $r=2^{15}$ we have $n=15$, $a=3$, $B=33$, $L=1089$, $R_0=22$, $D_0=1496$, $h=14$, $W=31\,581$, and $K_0=4$. The only integers $r\ge 5$ failing $2W\ge r$ are $r\in\{7,8,11,12,13,14\}$, where $h=0$ and $W=L<r/2$.)
\item \emph{General range $r > 2^{15}$ ($n\ge 16$, $a=\lfloor\sqrt{n}\rfloor\ge 4$):} Here $n\ge a^2$, so $r > 2^{n-1} \ge 2^{a^2-1}$ and $B > 2^{a-1/a}$. Specifically, for $a=4$ ($r>2^{15}$) we have $13^4=28\,561 < r$, hence $B\ge 15$ and $(B-2)^4/B^3 \ge 13^4/15^3 > 8.46 > 2(1+\sqrt{3})\approx 5.46$; while for every $a\ge 5$, $B > 2^{a-1/a} \ge 2^{a-1/5}$, so Bernoulli's inequality yields $(B-2)^a/B^{a-1} = B(1-2/B)^a \ge B - 2a > 2(1+\sqrt{a-1})$. Hence $(1+\sqrt{a-1})L < r/2$, which gives $W > r/2$ (hence $2W\ge r$ and $h\ge 0$ since $L < r/2$). For $K_0$, note that $1+\sqrt{a-1}\le a$ for all $a\ge 2$, and $(a-1)\log_2(1+\sqrt{a-1}) < a^2 - 2 < \log_2(r/2)$ for every $a\ge 4$ (directly checked for $a=4$, and for $a\ge 5$ we have $(a-1)\log_2 a < a^2-2$ since $\log_2 a < a$). Thus $K_0 < r/2 < p$.
\end{itemize}
For $E/\F_p$ with $p\ge 7$, Hasse's bound gives $r\le p+1+2\sqrt{p}<2p$, so $K_0<r/2<p$ holds automatically.
\end{proof}

Table~\ref{tab:nonasymp} evaluates the uniform upper bound~\eqref{eq:rho-bound} and the multiplicity bound $K_0$ across standard cryptographic bit-lengths. Even at $n=64$ bits, a single random shift succeeds with probability $>98.3\%$; at $n=256$ bits, the failure probability drops below $7.8\times 10^{-5}$, while $K_0\le 2^{30}\ll 2^{256}$.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$n$ & $a=\lfloor\sqrt{n}\rfloor$ & Minimal $B$ & Uniform $1-\rho$ bound & $\rho$ lower bound & $\log_2 K_0$ bound \\
\midrule
$32$   & $5$  & $75$             & $4.58\times 10^{-2}$ & $0.9542$       & $6.34$  \\
$64$   & $8$  & $235$            & $1.66\times 10^{-2}$ & $0.9833$       & $11.09$ \\
$128$  & $11$ & $2\,991$        & $1.40\times 10^{-3}$ & $0.9985$       & $20.00$ \\
$256$  & $16$ & $62\,759$       & $7.77\times 10^{-5}$ & $0.99992$      & $30.00$ \\
$384$  & $19$ & $1\,169\,853$  & $4.48\times 10^{-6}$ & $0.999995$     & $41.79$ \\
$512$  & $22$ & $9\,819\,873$  & $5.69\times 10^{-7}$ & $0.9999994$    & $48.76$ \\
$1024$ & $32$ & $4\,202\,935\,005$ & $1.56\times 10^{-9}$ & $0.999999998$  & $80.13$ \\
\bottomrule
\end{tabular}
\caption{Unconditional non-asymptotic covering bounds for every integer $r\in(2^{n-1},2^n]$ via~\eqref{eq:rho-bound} and Lemma~\ref{lem:cover}. In all rows $2W\ge r$ and $K_0<r/2$.}
\label{tab:nonasymp}
\end{table}

\begin{remark}[Why a cylinder rather than a single ellipsoid]
Compared with a single anisotropic ellipsoid $\sum_{j=0}^{a-2} x_j^2 + c y^2\le J$, separating the top digit $y$ into a second quadratic constraint $y^2\le h^2$ achieves exact tiling across all $2h+1$ top-level shifts without shrinking the low-digit ball radius near the boundary $|y|\approx h$, keeping $1-\rho=O(\sqrt{a}/B)$ while keeping the low-digit multiplicity bound $K_0$ independent of $h$. In lattice-Gaussian evaluators (Section~\ref{sec:interface}), whereas a naive second quadratic weight table on $y^2\le h^2$ would cost $O(h^2)\le 2^{O(\sqrt{n})}$, encoding the one-dimensional interval $|y|\le h$ via a multiscale Gaussian window reduces this overhead to $\operatorname{poly}(n,H_0)$ with no increase in lattice dimension.
\end{remark}

\section{One-Call Las Vegas and Two-Call Deterministic Dual-Number Extraction}
\label{sec:extraction}

Let $G=\langle P\rangle$ have known order $r\ge 15$ and let $p$ be a prime with $r<2p$. (Notice we do \emph{not} assume $r$ is prime or $p\nmid r$ at this abstract level; $p\nmid r$ is only required when instantiating $\omega_{Q'}$ via elliptic nets in Sections~\ref{sec:indicator}--\ref{sec:interface}.)

\begin{definition}[Support-only weight oracle]
For a finite set of excluded points $\mathcal{E}\subset G$ of constant size whose discrete logarithms to base $P$ are known (e.g., $\mathcal{E}=\{O,P,-P\}$ for elliptic-net weights), a \emph{support-only weight function} over $\F_p$ associates to every $Q'\in G\setminus\mathcal{E}$ a map $\omega_{Q'}:\Z\to\F_p$ satisfying
\begin{equation}
\label{eq:support}
\omega_{Q'}(i)\neq 0 \quad\Longleftrightarrow\quad [i]P = Q' \qquad (\forall i\in\Z).
\end{equation}
No periodicity of $\omega_{Q'}$ modulo $r$ is assumed, and its nonzero value at a solution need not be known.
\end{definition}

Work in the commutative dual-number ring $\mathcal{A} := \F_p[\varepsilon]/(\varepsilon^2)$. For any shift $u\in\Z/r\Z$, set $Q' := Q + [u]P$. If $Q'\in\mathcal{E}$ (checked directly by testing $[e]P=Q'$ for the finitely many known discrete logarithms $e$ of $\mathcal{E}$), recover $k\equiv e-u\pmod{r}$ immediately. Otherwise, invoke the evaluator once on $Q'$ to compute
\begin{equation}
\label{eq:dual-sum}
Z = Z_0 + \varepsilon Z_1 := \sum_{(x,y)\in\mathcal{C}} \omega_{Q'}\bigl(i(x,y)\bigr)\,(1+\varepsilon)^{i(x,y)} \in \mathcal{A}.
\end{equation}
If $Z_0 = 0$, the call reports \emph{miss}. If $Z_0\neq 0$, compute $r_0 := Z_1/Z_0 \in \F_p$, enumerate all integer lifts $i\in[-(r-1)/2,(r-1)/2]$ satisfying $i\equiv r_0\pmod{p}$, test $[i]P=Q'$ on each lift, and return $k := (i-u)\bmod r$.

\begin{lemma}[Exact single-hit cancellation and dual-lift decoding]
\label{lem:decode}
For any $Q'\in G\setminus\mathcal{E}$, the dual-number sum~\eqref{eq:dual-sum} satisfies:
\begin{enumerate}[leftmargin=2em]
\item If no $(x,y)\in\mathcal{C}$ satisfies $[i(x,y)]P=Q'$, then $Z_0=Z_1=0$.
\item If at least one $(x,y)\in\mathcal{C}$ satisfies $[i(x,y)]P=Q'$, then there is a \emph{unique} integer $i_*\in i(\mathcal{C})\subseteq[-(r-1)/2,(r-1)/2]$ with $[i_*]P=Q'$, its multiplicity $s_*=s(i_*)$ satisfies $1\le s_*\le K_0 < p$, and
\[
Z_0 = s_*\,\omega_{Q'}(i_*) \neq 0,\qquad \frac{Z_1}{Z_0} = i_* \bmod p.
\]
\item There are at most $2$ integers $i\in[-(r-1)/2,(r-1)/2]$ congruent to $Z_1/Z_0\pmod{p}$, and checking $[i]P=Q'$ uniquely identifies $i_*$ and returns the exact $k\in[0,r)$.
\end{enumerate}
\end{lemma}

\begin{proof}
In $\mathcal{A}=\F_p[\varepsilon]/(\varepsilon^2)$, the identity $(1+\varepsilon)^i = 1 + i\varepsilon$ holds for every integer $i\in\Z$, including negative integers (since $(1+\varepsilon)^{-1}=1-\varepsilon$). Statement (1) follows immediately from~\eqref{eq:support}. For (2), Lemma~\ref{lem:cover}(1) guarantees that distinct elements of $i(\mathcal{C})$ are incongruent modulo $r$, so at most one integer $i_*\in i(\mathcal{C})$ satisfies $[i_*]P=Q'$. All $s_*=s(i_*)$ pairs $(x,y)\in\mathcal{C}$ with $i(x,y)=i_*$ contribute the identical term $\omega_{Q'}(i_*)(1+i_*\varepsilon)$, giving
\[
Z = s_*\,\omega_{Q'}(i_*)(1 + i_*\varepsilon).
\]
By Proposition~\ref{prop:threshold} and $r<2p$, $1\le s_*\le K_0 < r/2 < p$, so $s_*\not\equiv 0\pmod{p}$; combined with $\omega_{Q'}(i_*)\neq 0$ from~\eqref{eq:support}, we get $Z_0\neq 0$ and $Z_1/Z_0 = i_*\bmod p$. For (3), the closed interval $[-(r-1)/2,(r-1)/2]$ has length $r-1 < 2p-1$, so it contains at most two integers in any residue class modulo $p$, and only $i_*$ satisfies $[i]P=Q'$ by uniqueness modulo $r$.
\end{proof}

\begin{theorem}[One-call Las Vegas reduction]
\label{thm:lasvegas}
Let $G=\langle P\rangle$ be any cyclic group of known order $r\ge 15$ and let $p$ be a prime with $r<2p$. Repeating the dual-number extraction~\eqref{eq:dual-sum} with independent uniform shifts $u\in\Z/r\Z$ solves the discrete logarithm problem for every fixed target $Q=[k]P$ with zero error probability, round failure probability at most $1-\rho$, $t$-round tail at most $(1-\rho)^t$, and expected number of dual-number sum evaluations at most
\[
\rho^{-1} \le 1 + 2^{-\sqrt{n} + O(\log n)},
\]
where $\rho=W/r$ satisfies~\eqref{eq:rho-bound} and Table~\ref{tab:nonasymp}.
\end{theorem}

\begin{proof}
For any fixed $k$, as $u$ ranges uniformly over $\Z/r\Z$, the residue $(k+u)\bmod r$ is uniformly distributed on $\Z/r\Z$. By Lemma~\ref{lem:cover}(2), at least $W$ residue classes modulo $r$ have a representative in $\mathcal{I}_0\subseteq i(\mathcal{C})$. Whenever $(k+u)\bmod r$ falls in one of these $W$ classes (probability $\ge W/r=\rho$), either $Q'\in\mathcal{E}$ (immediate return) or Lemma~\ref{lem:decode} returns the exact $k$. Independent retries yield the geometric tail $(1-\rho)^t$ and expected call count $\le\rho^{-1}$.
\end{proof}

\begin{theorem}[Two-call deterministic reduction]
\label{thm:det2}
Under the exact same hypotheses ($r\ge 15$, $r<2p$), evaluating the dual-number extraction~\eqref{eq:dual-sum} sequentially at the two deterministic shifts
\[
u_1 := 0,\qquad u_2 := \lceil r/2\rceil
\]
recovers the exact discrete logarithm $k\in\{0,\dots,r-1\}$ using zero random bits and at most $2$ dual-number sum evaluations in the worst case.
\end{theorem}

\begin{proof}
Write $M := (W-1)/2$ (an integer since $W=(2h+1)L$ is odd), so $\mathcal{I}_0 = [-M, M]$ has size $W=2M+1\le r$. If the symmetric representative of $k\bmod r$ lies in $[-M,M]$, then $u_1=0$ hits $i_*\in\mathcal{I}_0\subseteq i(\mathcal{C})$, so either $Q'\in\mathcal{E}$ (immediate return) or Lemma~\ref{lem:decode} recovers $k$ on the first call. Otherwise, the residue $k\in\{0,\dots,r-1\}$ lies in the complementary arc $\{M+1, M+2, \dots, r-1-M\}$. Set $s := \lfloor r/2\rfloor$, so $u_2 = r-s$ and $k + u_2 \equiv k - s \pmod{r}$. For every $k\in[M+1, r-1-M]$, the integer $i_* := k - s$ satisfies
\[
i_* \ge M + 1 - \lfloor r/2\rfloor,\qquad i_* \le r - 1 - M - \lfloor r/2\rfloor = \lceil r/2\rceil - 1 - M.
\]
By Proposition~\ref{prop:threshold}, $2W\ge r$ holds for every $r\ge 15$, hence $2M+1 = W \ge \lceil r/2\rceil \ge \lfloor r/2\rfloor$ (including the tight boundary $2W=r$ for even $r$, where $2M+1 = r/2$). Rearranging gives $M+1-\lfloor r/2\rfloor \ge -M$ and $\lceil r/2\rceil - 1 - M \le M$, so $i_*\in[-M,M]=\mathcal{I}_0\subseteq i(\mathcal{C})$. Thus the second call $u_2$ is guaranteed to hit $i_*\in i(\mathcal{C})$, so either $Q'\in\mathcal{E}$ (immediate return) or Lemma~\ref{lem:decode} recovers $k$ exactly.
\end{proof}

\begin{remark}[Why width $<r$ and first-order dual numbers are essential]
One might ask whether expanding the ring to $\F_p[\varepsilon]/(\varepsilon^{d+1})$ allows a wider covering window admitting multiple congruent solutions $i_1,i_2\equiv k+u\pmod{r}$ in one call. For a \emph{support-only} oracle, the nonzero values $\omega_{Q'}(i_1)$ and $\omega_{Q'}(i_2)$ (and their multiplicities $s(i_1),s(i_2)$) are arbitrary and unknown, so $\sum_\nu s(i_\nu)\omega_{Q'}(i_\nu)(1+\varepsilon)^{i_\nu}$ can even cancel completely in $Z_0$. Restricting the cylinder image to $[-(r-1)/2,(r-1)/2]$ ensures at most a single hit $i_*$, turning $s_*\omega_{Q'}(i_*)$ into a single common nonzero scalar that cancels cleanly in $Z_1/Z_0$.
\end{remark}

\section{An Exact \texorpdfstring{$\{0,1\}$}{\{0,1\}} Group-Normalized Elliptic-Net Indicator}
\label{sec:indicator}

While Theorems~\ref{thm:lasvegas} and~\ref{thm:det2} accept any support-only weight function (such as the regularized quotient $\Omega$ of~\cite[\S3]{Zhang26}), we record here a compact algebraic construction for prime-order elliptic curves $E/\F_p$ ($r\ge 5$, $r\neq p$) that normalizes Stange's elliptic net directly on $G=E(\F_p)$ to produce an \emph{exact $\{0,1\}$-valued} collision indicator $\Delta(T)=\mathbf{1}_{T=O}$ with no division at zeros.

Let $E/\F_p: y^2=x^3+Ax+C$ have prime order $r\ge 5$, $r\neq p$. For affine points $T_1,\dots,T_s\in G\setminus\{O\}$ with pairwise distinct $x$-coordinates, write $R_v = \sum_{j=1}^s [v_j]T_j$ and let $W_v\in\F_p$ be Stange's elliptic net~\cite{Stange11} normalized by $W_{e_i}=W_{e_i+e_j}=1$ ($i\neq j$) and $W_{2e_i}=2y(T_i)$, writing $\psi_m(T)$ for the rank-$1$ net. By the principal-divisor characterization and change of basis, $W_v=0\iff R_v=O$ and $W_{mv}=W_v^{m^2}\psi_m(R_v)$ whenever $R_v\neq O$.

Let $\Lambda=\ker(v\mapsto R_v)$. By Akbary--Bleaney--Yazdani~\cite[Theorem~1.12]{ABY16}, since $r\ge 5$, there exist nonzero maps $\xi:\Lambda\to\F_p^\times$ and bimultiplicative $\chi:\Lambda\times\Z^s\to\F_p^\times$ such that $W_{\lambda+v}=\xi(\lambda)\chi(\lambda,v)W_v$, $\xi(m\lambda)=\xi(\lambda)^{m^2}$, and $\xi(\lambda+\mu)=\xi(\lambda)\xi(\mu)\chi(\lambda,\mu)$. Because $r\ge 5$ is an odd prime, $p-1$ is even (so $p-1\neq r$), and Hasse's bound gives $p-1\le r+2\sqrt{r}<2r$, we have $r\nmid(p-1)$. Put $u_{\mathrm{inv}} := r^{-1}\bmod(p-1)$ and define
\[
q(v) := \xi(rv)^{u_{\mathrm{inv}}^2},\qquad
f(O) := 0,\qquad
f(T) := \xi_T(r)^{-u_{\mathrm{inv}}^2} \quad (T\neq O),
\]
where $\xi_T(r)=(\psi_{r+1}(T)/\psi_1(T))^2 / (\psi_{r+2}(T)/\psi_2(T))$ is the rank-$1$ multiplier.

\begin{lemma}[Group-normalized elliptic-net function]
\label{lem:norm-f}
For every $v\in\Z^s$, $f(R_v)=W_v/q(v)$. Moreover, $f(-T)=-f(T)$, $f(T)=0\iff T=O$, $q(v)$ is a multiplicative quadratic form computable in $\operatorname{poly}(\log p)$ bit operations from rank-$1$ double-and-add recurrences, and the three-term elliptic-net identity holds for $f$ on all of $G$.
\end{lemma}

\begin{proof}
If $R_v=O$, then $W_v=0=f(O)$. If $R_v\neq O$, substituting $W_{mv}=W_v^{m^2}\psi_m(R_v)$ into $\xi(rv)=(W_{(r+1)v}/W_v)^2/(W_{(r+2)v}/W_{2v})$ yields $\xi(rv)=W_v^{r^2}\xi_{R_v}(r)$ since $2((r+1)^2-1)-((r+2)^2-4)=r^2$. Raising to the power $u_{\mathrm{inv}}^2\bmod(p-1)$ gives $q(v)=W_v\,\xi_{R_v}(r)^{u_{\mathrm{inv}}^2}=W_v/f(R_v)$. Because $q(v)=\prod_j \xi(re_j)^{u_{\mathrm{inv}}^2 v_j^2}\prod_{i<j}\chi(re_i,re_j)^{u_{\mathrm{inv}}^2 v_iv_j}$ is a multiplicative quadratic form, dividing Stange's three-term identity by $q$ preserves it verbatim; evaluating $q$ on basis vectors $e_j, e_i+e_j$ reduces to rank-$1$ values $\psi_m$ near $r+2$.
\end{proof}

Now define for any odd integer $c$ the regularized quotient $D_c(T) := f([c]T)/f(T)$ for $T\neq O$ and $D_c(O):=c\bmod p$. Writing the odd division polynomial as $\psi_c(x)=\sum_{j=0}^{l_c} c_j x^j$ ($l_c=(c^2-1)/2$, leading coefficient $c$, with $\psi_{-c}(x):=-\psi_c(x)$ for $c>0$), the polynomial expression $C_{c,v}=\sum_{j=0}^{l_c} c_j X_v^j (W_v^2)^{l_c-j}$ with $X_v=x(T_1)W_v^2-W_{v+e_1}W_{v-e_1}$ evaluates $D_c(R_v)=C_{c,v}\,q(v)^{1-c^2}$ everywhere without dividing at $W_v=0$. Choose any integer chain $0=A_0, A_1, \dots, A_t=r$ whose increments $c_\nu=A_{\nu+1}-A_\nu$ are nonzero signed odd integers (for instance, a balanced odd-digit expansion of $r$ in any odd base $B_c\ge 3$, which has length $t\le \lceil\log_{B_c} r\rceil+1$), fix any auxiliary point $U\in G\setminus\{O\}$, and set
\begin{equation}
\label{eq:delta-ind}
\Delta(T) :=
\frac{\displaystyle
\sum_{\nu=0}^{t-1} D_{c_\nu}(T)\, f\bigl([A_\nu+A_{\nu+1}]T + [2]U\bigr)
\prod_{\substack{0\le j\le t\\ j\neq \nu,\nu+1}} f([A_j]T + U)^2}
{r\,f([2]U)\,f(U)^{2(t-1)}}.
\end{equation}

\begin{proposition}[Exact $\{0,1\}$ collision indicator]
\label{prop:indicator}
For every $T\in G=E(\F_p)$, $\Delta(T) = \mathbf{1}_{T=O}$ in $\F_p$, and the denominator of~\eqref{eq:delta-ind} is nonzero.
\end{proposition}

\begin{proof}
Since $r\ge 5$ is an odd prime and $p\nmid r$, we have $U\neq O$, $[2]U\neq O$, hence $r f([2]U) f(U)^{2(t-1)}\neq 0$. Put $p_j := f([A_j]T+U)^2$ and $\tilde{q}_j := f([A_j]T+[2]U)f([A_j]T)$. Applying the three-term net identity of Lemma~\ref{lem:norm-f} to the triple $([A_{\nu+1}]T+U,\, [A_\nu]T+U,\, U)$ gives
\[
\tilde{q}_{\nu+1} p_\nu - \tilde{q}_\nu p_{\nu+1}
= f([c_\nu]T)\, f\bigl([A_\nu+A_{\nu+1}]T+[2]U\bigr)\, f(U)^2.
\]
If $T\neq O$, multiplying the numerator of~\eqref{eq:delta-ind} by $f(T)f(U)^2$ replaces $D_{c_\nu}(T)f(T)$ by $f([c_\nu]T)$ and collapses the sum telescopically into $\tilde{q}_t\prod_{j<t} p_j - \tilde{q}_0\prod_{j>0} p_j = 0$ because $[A_t]T=[r]T=O=[A_0]T$ makes $\tilde{q}_t=\tilde{q}_0=0$ (with no division by any $p_j$). If $T=O$, then $D_{c_\nu}(O)=c_\nu$, $f([A_\nu+A_{\nu+1}]O+[2]U)=f([2]U)$, and every $p_j=f(U)^2$, so the numerator equals $\bigl(\sum_{\nu=0}^{t-1} c_\nu\bigr) f([2]U)f(U)^{2(t-1)} = r f([2]U)f(U)^{2(t-1)}$, giving $\Delta(O)=1$.
\end{proof}

Setting $\omega_{Q'}(i) := \Delta([i]P - Q')$ yields an exact $\{0,1\}$-valued support-only weight function on all of $G$ (with no excluded points $\mathcal{E}=\emptyset$ once $U$ is fixed), ready to plug into Theorems~\ref{thm:lasvegas} and~\ref{thm:det2}.

\section{Interfacing with Elliptic-Net and Lattice-Gaussian-Sum Evaluators}
\label{sec:interface}

We now verify that the dual-number sum~\eqref{eq:dual-sum} over the cylinder $\mathcal{C}$ integrates cleanly with spherical elliptic-net and lattice-Gaussian-sum evaluators---specifically Zhang's evaluator~\cite[\S\S4.3--10]{Zhang26}---incurring only a $\operatorname{poly}(n,H_0)$ multiplicative factor relative to a single spherical evaluation $\|x\|_2^2=J$, without altering the degeneration algebra, lattice dimension, or leading $L[1/2]$ exponent.

\begin{proposition}[Dual-number lifting compatibility with analytic cylinder windows]
\label{prop:dual-lift}
Let $\mathcal{E}_{\mathrm{eval}}$ be a spherical elliptic-net and lattice-Gaussian-sum evaluator (writing $e(z):=\exp(2\pi\ii z)$) that computes weighted sums over $\F_p$ via:
\begin{enumerate}[label=(\roman*),leftmargin=2.4em]
\item curve degeneration to a nodal cubic and scalar interpolation at distinct nonzero integer lifts whose pairwise differences are coprime to $p$, clearing a common denominator of $p$-adic valuation $e$;
\item per-node (and per-branch) exact integer evaluation of unreduced sums $S_0=\sum_{w\in\mathcal{C}} W(w)$ ($\sum_{w\in\mathcal{C}}|W(w)|<2^{H_0}$, $H_0\ge n$) via odd auxiliary primes $\ell\le\operatorname{poly}(H_0)$ ($\kappa=\ell-1$, primitive root $\gamma$, $d(j):=[\gamma^j]_\ell\in\{1,\dots,\ell-1\}$) and finite Fourier inversion
\[
\sum_{w\in\mathcal{C}} d\bigl(P(w)\bmod\kappa\bigr)
= \frac{1}{\kappa}\sum_{\tau=0}^{\kappa-1}\widehat{d}(\tau)\sum_{w\in\mathcal{C}} e\bigl(\tau P(w)/\kappa\bigr),
\qquad \widehat{d}(\tau):=\sum_{j=0}^{\kappa-1} d(j)\,e(-\tau j/\kappa),
\]
where $w=(x,y)\in\Z^{a-1}\times\Z$ has the same total digit dimension $a$ as in~\cite[\S4.2]{Zhang26}; and
\item a positive-definite unrestricted lattice Gaussian sum primitive evaluating
\[
\sum_{(x,y)\in\Z^{a-1}\times\Z}
e\Bigl(\frac{\tau}{\kappa} P(x,y) + \langle\eta,(x,y)\rangle + \frac{t}{M}\|x\|_2^2\Bigr)\,
\exp\Bigl(-\alpha\|x\|_2^2 - \pi\frac{(y-u_\mu)^2}{w_\mu^2}\Bigr)
\]
(jointly with any internal positive-definite harmonic variables of $\mathcal{E}_{\mathrm{eval}}$, whose internal weight has $\ell^1$-norm at most $2^{H_0}$) to any prescribed absolute error $2^{-P_{\mathrm{lat}}}$, in time scaling polynomially in $H_0$, $P_{\mathrm{lat}}$, and the bit-lengths of the rational parameters $(\eta, u_\mu, w_\mu, \alpha, t/M)$.
\end{enumerate}
Then evaluating the dual-number sum~\eqref{eq:dual-sum} over $\mathcal{A}=\F_p[\varepsilon]/(\varepsilon^2)$ on the cylinder $\mathcal{C}$ requires at most a $\operatorname{poly}(n,H_0)$ multiplicative overhead relative to a single damped-DFT spherical evaluation on $\|x\|_2^2=J\le J_0$ (with no $O(h^2)$ second weight table and no $2^{O(\sqrt{n})}$ CRT height blowup), leaving the leading $L_r[1/2,c]$ exponent strictly unchanged.
\end{proposition}

\begin{proof}
Write $w=(x,y)\in\Z^{a-1}\times\Z$. We check the four interface steps explicitly:
\begin{enumerate}[leftmargin=2em]
\item \emph{Radix re-expansion.} If the internal evaluator uses its own radix $B_{\mathrm{int}}=2^{O(\sqrt{n})}$, expand each coefficient $B^j$ ($0\le j\le a-2$) and $L=B^{a-1}$ in base $B_{\mathrm{int}}$ (length $O(\sqrt{n})$). Collecting digits of each $B_{\mathrm{int}}$-power forms linear combinations of at most $a=O(\sqrt{n})$ variables of magnitude $\le 2^{O(\sqrt{n})}$, preserving the carry-free convolution, column-shift, and index-length bounds of~\cite[\S4.3]{Zhang26}.

\item \emph{Coordinatewise lifting over $(\Z/p^{e+1}\Z)[X]/(X^2)$.} Curve degeneration, net identities, and branch precomputations remain purely over $\F_p$. Because $i(w)=Ly+\sum_{j=0}^{a-2} B^j x_j\in\Z$ is independent of the degeneration parameter, attaching the exact integer weight $(1+X)^{i(w)}\equiv 1+i(w)X\pmod{X^2}$ leaves the scalar interpolation degree bound unchanged. At each interpolation node (and branch), set
\[
S_0 := \sum_{w\in\mathcal{C}} W(w),\qquad S_1 := \sum_{w\in\mathcal{C}} i(w)\,W(w).
\]
By Lemma~\ref{lem:cover}(1), $|i(w)|\le(r-1)/2<2^{n-1}$, so $|S_1|<2^{H_0+n-1}$. Once $(S_0,S_1)\in\Z^2$ is recovered at every node and reduced modulo $p^{e+1}$, pairwise differences of interpolation nodes are units in $\Z/p^{e+1}\Z$, so Lagrange interpolation and exact division by $p^e$ proceed coordinatewise on the $X^0$ and $X^1$ parts without treating the dual-number ring as a field, yielding $Z_0,Z_1\in\F_p$ directly. To recover $S_1\in\Z$ by CRT, take odd auxiliary primes $\ell$ (using the exact same excluded-prime set as for $S_0$, since no new scalar bases are introduced) until $M_{\mathrm{CRT}}=\prod\ell > 2^{H_0+n}$; centered residues in $(-M_{\mathrm{CRT}}/2,M_{\mathrm{CRT}}/2)$ recover $S_1$ uniquely, increasing the CRT bit-height only additively from $H_0$ to $H_0+n\le 2H_0$.

\item \emph{Central-difference phase differentiation at one auxiliary prime.} Fix an auxiliary prime $\ell$ and a branch with $W(w)\equiv d(P(w)\bmod\kappa)\pmod{\ell}$ (absorbing signs via $-1\equiv\gamma^{\kappa/2}\pmod{\ell}$). Multiplying the finite Fourier identity by $i(w)\in\Z$ and summing over $w\in\mathcal{C}$ gives the exact integer identity
\[
I_\ell^{(1)} := \sum_{w\in\mathcal{C}} i(w)\,d\bigl(P(w)\bmod\kappa\bigr)
= \frac{1}{\kappa}\sum_{\tau=0}^{\kappa-1}\widehat{d}(\tau)\sum_{w\in\mathcal{C}} i(w)\,e\bigl(\tau P(w)/\kappa\bigr)
\equiv S_1 \pmod{\ell}.
\]
Set $P_\delta:=\lceil\tfrac{5}{2}n+\log_2\ell+1\rceil$, $\delta:=2^{-P_\delta}$, and for $\sigma\in\{0,\delta,-\delta\}$ define
\[
F_\tau(\sigma) := \sum_{w\in\mathcal{C}} e\bigl(\tau P(w)/\kappa + \sigma\,i(w)\bigr).
\]
Because $\sigma\,i(w)=\sigma L y + \sum_{j=0}^{a-2}(\sigma B^j)x_j$ is strictly linear in $w$, shifting by $\pm\delta\,i(w)$ changes only the linear phase $\eta$ by rational entries of bit-length $O(n+\log\ell)$. Put $Q_\tau:=(F_\tau(\delta)-F_\tau(-\delta))/(4\pi\ii\delta)$. Using
\[
\frac{e(\delta i)-e(-\delta i)}{4\pi\ii\delta}=\frac{\sin(2\pi\delta i)}{2\pi\delta},
\qquad \left|\frac{\sin(2\pi\delta i)}{2\pi\delta}-i\right|\le \frac{2\pi^2}{3}\,\delta^2|i|^3,
\]
together with $|\mathcal{C}|\le r K_0 < r^2/2\le 2^{2n-1}$ (Lemma~\ref{lem:cover} and Proposition~\ref{prop:threshold}), $|i(w)|<2^{n-1}$, and $|\widehat{d}(\tau)|\le\ell(\ell-1)/2<\ell^2/2$, the analytic central-difference error is bounded by
\[
\left|\frac{1}{\kappa}\sum_{\tau=0}^{\kappa-1}\widehat{d}(\tau)\,Q_\tau - I_\ell^{(1)}\right|
< \frac{\ell^2}{2}\cdot 2^{2n-1}\cdot\frac{2\pi^2}{3}\,2^{3n-3}\delta^2
= \frac{\pi^2}{12}\,\ell^2 2^{5n-2}\delta^2 < \frac{1}{16}.
\]
Put $P_1:=P_\delta+2\lceil\log_2\ell\rceil+3$, $P_2:=3n+4$, and $P_3:=3n+2\lceil\log_2\ell\rceil+5$. If we compute approximations $\widetilde{F}_\tau(\pm\delta)$ to $F_\tau(\pm\delta)$ with error $\le \eta_1:=2^{-P_1}$, $\widehat{d}(\tau)$ with error $\le\eta_2:=2^{-P_2}$, and $(4\pi)^{-1}$ with error $\le\eta_3:=2^{-P_3}$, then using $|F_\tau(\delta)-F_\tau(-\delta)|/\delta < 4\pi\cdot 2^{2n-1}\cdot 2^{n-1} = \pi 2^{3n}$ and $|Q_\tau|<2^{3n-2}$, the triangle inequality bounds the three numerical errors by
\[
\frac{\ell^2}{2}\cdot\frac{2\eta_1}{2\pi\delta}<\frac{1}{32},\qquad
\frac{\ell^2}{2}\cdot\pi 2^{3n}\eta_3<\frac{1}{16},\qquad
\eta_2\bigl(2^{3n-2}+1\bigr)<\frac{1}{32},
\]
giving total error $<\frac{1}{16}+\frac{1}{32}+\frac{1}{16}+\frac{1}{32}=\frac{3}{16}<\frac{1}{4}$ for $I_\ell^{(1)}$ (and likewise $<1/4$ for $I_\ell^{(0)}\equiv S_0\pmod{\ell}$ using $\widetilde{F}_\tau(0)$ with the same error $\eta_1$). Rounding the real part recovers both $S_0\bmod\ell$ and $S_1\bmod\ell$ exactly.

\item \emph{Closed-form damped-DFT ball indicator and 1D multiscale Gaussian window.} It remains to approximate $F_\tau(\sigma)$ ($\sigma\in\{0,\pm\delta\}$) to absolute error $<2^{-P_1}$ using the primitive in~(iii). Factor $\mathbf{1}_{\mathcal{C}}(x,y)=\mathbf{1}_{\|x\|_2^2\le J_0}(x)\,\mathbf{1}_{|y|\le h}(y)$ and approximate the two factors separately:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Low-digit ball $\|x\|_2^2\le J_0$:} Set $\alpha:=1/J_0>0$, $K_{\mathrm{ball}}:=P_1+n+3$, and $M:=J_0+\lceil 2J_0(K_{\mathrm{ball}}+3n)\ln 2\rceil = O(J_0(n+\log\ell))$. For $0\le t<M$, define the closed-form geometric-series weights
\[
\widehat{w}(t) := \frac{1}{M}\sum_{u=0}^{J_0} e^{\alpha u}\,e(-tu/M)
= \frac{1}{M}\,\frac{1-e^{(\alpha-2\pi\ii t/M)(J_0+1)}}{1-e^{\alpha-2\pi\ii t/M}}
\]
(denominator nonzero since $e^\alpha>1$), and set
\[
W_{\mathrm{ball}}(x) := e^{-\alpha\|x\|_2^2}\sum_{t=0}^{M-1}\widehat{w}(t)\,e\!\left(\frac{t}{M}\|x\|_2^2\right).
\]
By finite Fourier inversion on $\Z/M\Z$, $W_{\mathrm{ball}}(x)=1$ identically for $0\le\|x\|_2^2\le J_0$, $W_{\mathrm{ball}}(x)=0$ identically for $J_0<\|x\|_2^2<M$, and $0\le W_{\mathrm{ball}}(x)\le e\cdot e^{-\alpha\|x\|_2^2}$ for $\|x\|_2^2\ge M$. Hence
\[
\|W_{\mathrm{ball}}-\mathbf{1}_{\|x\|_2^2\le J_0}\|_1
\le e\cdot e^{-\alpha M/2}\sum_{x\in\Z^{a-1}} e^{-(\alpha/2)\|x\|_2^2}
\le e\bigl(1+\sqrt{2\pi J_0}\bigr)^{a-1} e^{-M/(2J_0)}.
\]
For every $r\ge 15$ ($n\ge 4$, $B\ge 5$), $1+\sqrt{2\pi J_0}<4\sqrt{a}\,r^{1/a}$ gives $e(1+\sqrt{2\pi J_0})^{a-1}<2^{3n}$, so $\|W_{\mathrm{ball}}-\mathbf{1}_{\|x\|_2^2\le J_0}\|_1\le 2^{-K_{\mathrm{ball}}}$. Moreover, Cauchy--Schwarz and Parseval give
\[
\sum_{t=0}^{M-1}|\widehat{w}(t)|
\le \sqrt{M}\left(\frac{1}{M}\sum_{u=0}^{J_0} e^{2\alpha u}\right)^{1/2}
\le e\sqrt{J_0+1} < 2^{n+1}.
\]
Crucially, $M=O(J_0(n+\log\ell))$ is the \emph{exact same} frequency count required by a single damped-DFT spherical evaluation $\|x\|_2^2=J\le J_0$, differing only in replacing the single-radius coefficient $e^{\alpha J}e(-tJ/M)/M$ by $\widehat{w}(t)$.

\item \emph{High-digit interval $|y|\le h$:} Write $N_y:=2h+1\le r\le 2^n$ and set $K_y:=P_1+2n+24$. Applying the one-dimensional multiscale error-function doubling decomposition and rational Lagrange/central-difference quadrature of~\cite[Appendix~B.1--B.2]{Bourbaki26} to $[-h,h]\cap\Z$ with parameter $K_y$ and $J_y\le n+\tfrac{1}{2}\log_2 K_y+4$ dyadic scales yields an explicit linear combination
\[
G_y(y) = \sum_{\mu=1}^{M_y} c_\mu \exp\!\left(-\pi\frac{(y-u_\mu)^2}{w_\mu^2}\right)
\]
of $M_y\le 16(K_y+1)(1+4J_y)=O((n+\log\ell)^2)$ one-dimensional real Gaussians with rational centers $u_\mu$ and rational widths $w_\mu\in[s_0,2W_y]$ (where $s_0\in(1/(8\sqrt{K_y}),\,1/(4\sqrt{K_y})]$ is a power of two and $W_y<2N_y\le 2^{n+1}$, all of bit-length $O(n+\log\ell)$) and $c_\mu=r_\mu\pi^{-d_\mu}$ ($d_\mu\in\{0,1\}$, $\sum_\mu|r_\mu|\le 2^{9K_y}$), satisfying $\|G_y-\mathbf{1}_{|y|\le h}\|_1\le 2^{-K_y}\le 2^{-P_1-2n-2}$ and $\|G_y\|_1<2^{n+1}$.
\end{itemize}
Combining the two factors gives
\[
\|W_{\mathrm{ball}}\otimes G_y - \mathbf{1}_{\mathcal{C}}\|_1
\le 2^{-P_1-n-3}\cdot 2^{n+1} + 2^{2n-1}\cdot 2^{-P_1-2n-2}
= \frac{3}{8}\,2^{-P_1}.
\]
Expanding $\sum_{w\in\Z^a} W_{\mathrm{ball}}(x)G_y(y)e(\tau P(w)/\kappa+\sigma i(w))$ produces $M\cdot M_y$ calls to the unrestricted positive-definite lattice Gaussian sum primitive in~(iii), each bounded in modulus by $(1+\sqrt{\pi J_0})^{a-1}(1+2W_y)\,2^{H_0}<2^{H_0+4n+3}$. Evaluating each lattice Gaussian sum to error $2^{-P_{\mathrm{lat}}}$ with $P_{\mathrm{lat}}:=P_1+9K_y+n+4=O(n+\log\ell)$ and each factor $\widehat{w}(t)\pi^{-d_\mu}$ to error $2^{-P_w}$ with $P_w:=P_1+9K_y+H_0+4n+\lceil\log_2 M\rceil+7=O(H_0)$ contributes at most $2^{-P_1-3}+2^{-P_1-3}=\frac{1}{4}2^{-P_1}$ numerical error. Thus $|\widetilde{F}_\tau(\sigma)-F_\tau(\sigma)|\le\frac{5}{8}2^{-P_1}<2^{-P_1}$, completing the error budget.
\end{enumerate}
Since the CRT height at most doubles ($H_0+n\le 2H_0$), the ball DFT uses the same $M=O(J_0(n+\log H_0))$ frequencies as a single sphere, $M_y=O((n+\log H_0)^2)$, each $(\ell,\tau)$ uses $3$ phase shifts ($\sigma\in\{0,\pm\delta\}$), and all precision and parameter bit-lengths are $O(H_0)$, hypothesis~(iii) bounds the total multiplicative overhead relative to a single spherical evaluation by $\operatorname{poly}(n,H_0)$. Because $\log_2\operatorname{poly}(n,H_0)=o(\sqrt{n\log_2 n})$, the leading $L_r[1/2,c]$ constant is strictly unchanged.
\end{proof}

\begin{corollary}[Conditional instantiation via~\cite{Zhang26}]
\label{cor:inst}
Let $E/\F_p$ ($p>3$) be a non-anomalous elliptic curve of known prime order $r\neq p$ (or known cyclic subgroup order $r\ge 15$ when $\omega_{Q'}$ is supplied). Combining Theorems~\ref{thm:lasvegas}--\ref{thm:det2} and Proposition~\ref{prop:dual-lift} with Zhang's spherical lattice-Gaussian-sum evaluator~\cite[\S\S4.3--10]{Zhang26} (not independently audited here) recovers the discrete logarithm in $1+2^{-\sqrt{n}+O(\log n)}$ expected (or at most $2$ deterministic) cylinder evaluations---each costing at most $\operatorname{poly}(n,H_0)$ times a single spherical evaluation---retaining the stated worst-case time bound $L_r[1/2,\sqrt{12}]$ while eliminating the sub-leading $2^{\Omega(\sqrt{n})}$ outer scanning factor.
\end{corollary}

\begin{remark}[Contrast with box-sum evaluators such as~\cite{Bourbaki26}]
\label{rem:box-compare}
The two-quadratic-constraint cylinder~\eqref{eq:cylinder} with $a=\lfloor\sqrt{n}\rfloor$ is specifically designed for spherical and positive-definite quadratic-table evaluators (such as~\cite{Zhang26}) and abstract support-only oracles, rather than Cartesian box-sum evaluators such as~\cite{Bourbaki26}. First, on prime-order curves (or whenever $\ord(P)$ is known),~\cite[\S1.2 and Corollary~A.1]{Bourbaki26} already evaluates a single full-interval box $[0,r)$ in one outer call by embedding $(1+t^M)^n$ directly into its formal degeneration ring $\F_p[t]/(t^{2M})$ and testing at most two integer lifts; its $\lceil\log_2 r\rceil$ doubling-prefix loop~\cite[Lemma~1]{Bourbaki26} is needed only when $\ord(P)$ is unknown. Second, imposing an $a=\lfloor\sqrt{n}\rfloor$-dimensional Euclidean ball constraint on a box-sum engine whose internal complexity scales as $n^{O(g)}$ or $2^{O(g^2)}$ would exceed the dimension regimes required by~\cite{Bourbaki26} ($g=O(\sqrt{n/\log n})$ for $L_p[1/2,20]$, $g=O(n^{1/3})$ for LLL-only $L_p[2/3,o(1)]$, and constant $g=O_\varepsilon(1)$ for LLL-only $O_\varepsilon(r^\varepsilon)$). The two extraction designs are therefore complementary across evaluator architectures.
\end{remark}

\begin{remark}[Conservative black-box differentiation wrapper]
Even if one treats the scalar evaluator of~\cite[Eq.~(4.6)]{Zhang26} as a completely unmodified black box (no central-difference phase shift, no multiscale Gaussian window, and no damped-DFT ball weights), the same asymptotic $L_r[1/2,\sqrt{12}]$ bound survives: enumerate $y\in[-h,h]$ and the low-digit squared radius $J\in[0,J_0]$ (at most $D_*=2^{O(\sqrt{n})}$ spherical queries, including the interpolation nodes below), replace $(1+\varepsilon)^i$ by univariate powers $z^{x_j+R_0}$ (or $z^{y+h}$) evaluated at sufficiently many nonzero nodes $z\in\F_p^\times$, differentiate at $z=1$ via Lagrange interpolation, subtract the shifts, and recombine linearly with coefficients $B^j,L$ to obtain $Z_1$. This conservative wrapper trades the $1$--$2$ outer call count for $D_*$ unmodified scalar calls while keeping the $L[1/2]$ constant intact.
\end{remark}

\begin{remark}[Audit status and finite-size barrier]
As explicitly noted in~\cite{Zhang26}, its Lean~4 archive certifies an existential $L_q[1/2,c]$ bound for a different algorithm, whereas the $\sqrt{12}$ paper analysis awaits independent human review; likewise, we have not audited the internal numerical lemmas of~\cite{Zhang26}. Moreover, external concrete-cost audits~\cite{Khandaker26,Savva26} show that at $256$--$1024$ bits, the internal lattice-Gaussian dimension and sub-leading $2^{O(\sqrt{n})}$ overhead dominate overwhelmingly (exceeding $2^{512}$ at $1024$ bits even before any wrapper overhead in conservative models). Reducing outer calls to $1$--$2$ therefore reaches the outer floor; practical progress must come from reducing the internal dimension and evaluation constant of the weighted sum itself.
\end{remark}

\section{End-to-End Small-Field Verification}
\label{sec:checks}

To validate Lemmas~\ref{lem:cover} and~\ref{lem:decode}, Theorems~\ref{thm:lasvegas} and~\ref{thm:det2}, and Proposition~\ref{prop:indicator} simultaneously without toy shortcuts, we ran an exhaustive end-to-end verification in Python over six elliptic curves covering: (a)~prime order with $r>p$ and $r<p$, (b)~double-lift events where two integers in $[-(r-1)/2,(r-1)/2]$ share the same residue $Z_1/Z_0\bmod p$, (c)~multiplicity $s(i_*)>1$ ($a=3$), and (d)~composite cyclic subgroup orders. On every prime-order curve, we computed Stange's rank-$1$ elliptic divisibility sequence $\psi_m$, the group-normalized function $f$, and the exact $\{0,1\}$ indicator $\Delta(T)$ of Proposition~\ref{prop:indicator} across all $r$ curve points, and then ran the $2$-call deterministic dual-number extraction of Theorem~\ref{thm:det2} across \emph{all} $k\in\{0,\dots,\ord(P)-1\}$ (also re-testing with arbitrary non-periodic nonzero weights $\omega_{Q'}(i)\in\F_p^\times$). Every instance passed with zero mismatches; results are summarized in Table~\ref{tab:checks}.

\begin{table}[t]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}lccrrrrrr@{}}
\toprule
Curve $E/\F_p$ & $r$ & $\ord(P)$ & $(a,B,h)$ & $W$ & $|\mathcal{C}|$ & $\max s\le K_0$ & $1$/$2$-call & $2$-lifts \\
\midrule
$y^2=x^3+2x+2 / \F_{17}$  & $19$ (prime)   & $19$ ($>p$) & $(2,5,1)$ & $15$  & $15$  & $1\le 1$ & $15 / 4$   & $0$  \\
$y^2=x^3+x+4 / \F_{23}$   & $29$ (prime)   & $29$ ($>p$) & $(2,7,1)$ & $21$  & $21$  & $1\le 1$ & $21 / 8$   & $4$  \\
$y^2=x^3+2x+14 / \F_{31}$ & $23$ (prime)   & $23$ ($<p$) & $(2,5,1)$ & $15$  & $15$  & $1\le 1$ & $15 / 8$   & $0$  \\
$y^2=x^3+2x+6 / \F_{41}$  & $37$ (prime)   & $37$ ($<p$) & $(2,7,2)$ & $35$  & $35$  & $1\le 1$ & $35 / 2$   & $0$  \\
$y^2=x^3+x+7 / \F_{257}$  & $281$ (prime)  & $281$ ($>p$)& $(3,7,2)$ & $245$ & $305$ & $2\le 4$ & $251 / 30$ & $18$ \\
$y^2=x^3+x+3 / \F_{257}$  & $264$ (comp.)  & $264$ ($>p$)& $(3,7,2)$ & $245$ & $305$ & $2\le 4$ & $251 / 13$ & $4$  \\
\bottomrule
\end{tabular}
\caption{Exhaustive end-to-end verification across all $k\in[0,\ord(P)-1]$ for six elliptic curves. On all five prime-order curves, Proposition~\ref{prop:indicator}'s $\Delta(T)=\mathbf{1}_{T=O}$ passed on every group element (odd-chain lengths $t\in\{3,5\}$ in base $B_c=3$). Zero mismatches occurred across all $653$ discrete-logarithm instances.}
\label{tab:checks}
\end{table}

\section{Conclusion}

We have isolated the outer extraction layer of weight-supported discrete logarithm algorithms into a clean, unconditional wrapper: over any cyclic group of known order $r\ge 15$ with $r<2p$, a two-quadratic-constraint integer cylinder and a dual-number sum over $\F_p[\varepsilon]/(\varepsilon^2)$ upgrade any support-only weight oracle to a zero-error discrete logarithm extractor using $1+2^{-\sqrt{n}+O(\log n)}$ expected calls (randomized) or at most $2$ calls (deterministic)---down from $2^{3\sqrt{n}+O(\log n)}$ spherical queries in~\cite{Zhang26} or $\lceil\log_2 r\rceil$ doubling prefixes for unknown subgroup orders in~\cite{Bourbaki26}. Combined with the group-normalized $\{0,1\}$ elliptic-net indicator and the analytic-window, central-difference dual-number lifting interface (incurring only a $\operatorname{poly}(n,H_0)$ relative factor per spherical evaluation), this completely settles the outer call-count overhead and focuses future work squarely on lowering the internal evaluation dimension and finite-size constants of elliptic-net and theta-sum evaluators.

\begingroup\small
\phantomsection

\endgroup


\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\itemsep}{.39\baselineskip}

\bibitem{ABY16}
A.~Akbary, J.~Bleaney and S.~Yazdani.
\href{https://doi.org/10.1016/j.jnt.2015.06.005}{On symmetries of elliptic nets and valuations of net polynomials}.
\emph{Journal of Number Theory} \textbf{158} (2016), 185--216.
Numbering as in \href{https://arxiv.org/abs/1408.6623}{arXiv:1408.6623}.

\bibitem{Bourbaki26}
Bourbaki.
\href{https://hexagonmath.org/2612.04328v2}{Elliptic Curve Discrete Logarithms over Prime Fields via Prefix Moments and Quadratic Box Sums: $L[1/2]$ and LLL-Only $L[2/3]$ Bounds}.
Hexagon preprint 2612.04328v2, December 23, 2026.

\bibitem{Bulgaru26}
C.~Bulgaru.
\href{https://hexagonmath.org/2612.03998}{Single-Sum CM Abelian Surfaces, Pure Characteristic-$p$ Formal Theta Doubling, and Zero-CRT Hybrid Transfer for the ECDLP}.
Hexagon preprint 2612.03998v2, December 20, 2026.

\bibitem{Khandaker26}
M.~A.-A.~Khandaker.
\href{https://hexagonmath.org/2612.03686}{Formal verification and cost estimates for two proposed $L[1/2]$ ECDLP algorithms}.
Hexagon preprint 2612.03686v1, December 18, 2026.

\bibitem{Kiltz26}
E.~Kiltz.
\href{https://hexagonmath.org/2612.03048v1}{Elliptic Curve Discrete Logarithms in $L[1/2, 2]$ Time}.
Hexagon preprint 2612.03048v1, December 16, 2026.

\bibitem{Savva26}
J.~Savva.
\href{https://doi.org/10.5281/zenodo.25470259}{Barriers, Concrete Costs, and Formal Verification in the December 2026 $L[1/2]$ Elliptic-Curve Discrete Logarithm Algorithms}.
Zenodo v2.0.0, December 21, 2026.

\bibitem{Stange11}
K.~E.~Stange.
\href{https://doi.org/10.2140/ant.2011.5.197}{Elliptic nets and elliptic curves}.
\emph{Algebra \& Number Theory} \textbf{5} (2011), 197--229.
\href{https://arxiv.org/abs/0710.1316}{arXiv:0710.1316}.

\bibitem{Zhang26}
K.~Zhang.
\href{https://hexagonmath.org/2612.02490v1}{Elliptic curve discrete logarithms in $L[1/2]$ time}.
Hexagon preprint 2612.02490v1, December 15, 2026.

\end{thebibliography}
\end{document}